\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Deleting a dividing edge can preserve identifiability},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 93B30, 13P25, 05C20},
  pdfkeywords={linear compartmental models, structural identifiability, singular locus}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{full}{3{,}294{,}539{,}184{,}163{,}110{,}864{,}814{,}080}{%
  \ifstrequal{#1}{minor}{68{,}174{,}022{,}364{,}970{,}876{,}928}{%
  \ifstrequal{#1}{pairs}{13}{%
  \ifstrequal{#1}{slope}{1{,}049{,}771{,}711{,}452{,}209{,}337{,}073{,}664}{%
  \ifstrequal{#1}{survivors}{13}{%
  \textbf{[MISSING VAL: #1]}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{pairs}{thirteen}{%
  \ifstrequal{#1}{survivors}{thirteen}{%
  \textbf{[MISSING WORD: #1]}}}%
}

\title[Deleting a dividing edge can preserve...]{Deleting a dividing edge can preserve identifiability}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 21, 2026}
\subjclass[2020]{93B30, 13P25, 05C20}
\keywords{linear compartmental models, structural identifiability, singular locus}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $2$ of $2$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/arxiv-2102-04417-identifiability-of-linear-compa-prove}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Deleting a dividing edge can preserve generic local identifiability in a strongly connected linear compartmental model. For every $n\ge 6$ we construct such a model with two inputs, one output and one leak, disproving Conjecture 2.20 of Chan, Johnston, Shiu, Sobieska and Spinner. For every admissible sequence of attachments to the six-compartment core, both graphs remain strongly connected. The deleted edge rate divides the coefficient Jacobian determinant exactly once. At zero rate the generic kernel direction is transverse to the deletion hyperplane (Section~4.1). All $3n-5$ surviving rates remain locally identifiable at generic positive points. A field degree bound explains why the same construction cannot work for a square coefficient map with a rational inverse. Companion page and archive: \url{https://mathdiscoveries.org/results/arxiv-2102-04417-identifiability-of-linear-compa-prove}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}
For a square coefficient map $F(x,t)$ with $\det J_F\ne0$, an edge of rate $t$ is \emph{dividing} if $t\mid\det J_F$. Then $J_F(x,0)$ is singular. Deletion also removes its last column, so $G(x)=F(x,0)$ may retain full rank.
\subsection{Prior work}
For generically locally identifiable parents with both graphs strongly connected, Chan et al.~\cite{chan2021} predict unidentifiability after such deletion (Section~2.4, Conjecture~2.20). We use their rank criterion (Proposition~2.11) as in their proof of Theorem~4.1. That theorem treats square models with one input, one output, no leaks and distance increasing by at least two. In our family both inputs remain at distance two from the output, and the leak remains in place. Definition~3.7 assumes one input and Example~4.5 tests one of several minors.

Gross et al.~\cite{gross2017} assume a single collocated input and output (Theorem~3.1, third preprint version). Example~3.3 deletes two edges and Question~3.4 concerns one dividing edge. See also graph operations~\cite{operations}, leak counterexamples~\cite{gog2024}, graph classes~\cite{survey} and cycle singularities~\cite{cycles}.
\subsection{The family}
In order $U,B,O,S,V,T$, drive $U,V$ independently, observe $O$ and leak only at $T$. Read $UB$ as $U\to B$ and $\emptyset$ as exterior.
\[
\begin{array}{c|ccccccc}
 &a&b&c&d&e&f_1&g\\
 &UB&BO&OU&OS&SV&VB&ST\\ \hline
 &h&i&j&k&l&m&t\\
 &TB&VU&OV&OB&US&T\emptyset&UT
\end{array}
\]
For each of $n-6$ new vertices $w$, choose distinct base vertices $p,q$ other than the pairs $\{B,O\},\{S,T\}$. Choose a return vertex $v\in\{U,V\}$. Add $p\to w,q\to w,w\to v$ at rates $\alpha,\beta,\rho$. Choices may repeat and $v$ may equal either source. All rates are independent.

\begin{theorem}[Deletion with full surviving rank]\label{thm:family}
For every $n\ge6$ and every such assignment, both graphs are strongly connected. Every one of the $3n-4$ parent coefficient slots defined below is nonconstant. The parent determinant is nonzero and divisible by $t$ exactly once. The generic ranks before and after deleting $U\to T$ are $3n-4$ and $3n-5$, respectively, even if any constant rows are dropped after deletion. Each real map is locally injective outside a closed null set, hence on an open dense set of full measure in its own rate space and relatively in its strictly positive orthant.
\end{theorem}

First, we establish singularity by an infinitesimal change of coordinates. Second, we show that each attachment preserves a simple zero and full deleted rank (Figure~\ref{fig:architecture}).
\begin{figure}[t]
\centering
\includegraphics[width=0.97\textwidth]{figures/discovery_architecture.png}
\caption{The upper argument forces divisibility. The lower one controls multiplicity and deleted rank.}
\label{fig:architecture}
\end{figure}

\section{Coefficients and the Singular Direction}
In $A$ sum $u(e_i-e_j)e_j^T$ for flows $j\to i$ of rate $u$ and $-me_Te_T^T$ for leakage. Put $R=(sI-A)^{-1}$, $D=\det(sI-A)$ and $N_j=DR_{Oj}$. Applying the adjugate to $(\partial I-A)z=\sum_{j=U,V}e_ju_j$ gives $D(\partial)z_O=\sum_j N_j(\partial)u_j$ for time derivative $\partial$. Use uncancelled coefficients~\cite{chan2021} and rank over the rate field to test local injectivity almost everywhere~\cite[Propositions~2.3 and~2.14]{operations}.
\begin{lemma}[Coordinates]\label{lem:slots}
For the whole family both graphs are loopless and strongly connected. The parent has $3n-4$ rates and the deletion has $3n-5$. The parent polynomial $D$ is monic of degree $n$, and $\deg N_j\le n-3$ for both inputs. Hence the $3n-4$ slots obtained by listing
\[
 D-s^n,\quad N_U,\quad N_V
\]
in increasing powers through $n-1,n-3,n-3$, respectively, include all potentially variable coefficients.
\end{lemma}
\begin{proof}
Even without $UT$, every base vertex reaches $O$ and is reached from it via direct edges or paths through $B$ or $S$. Attachments connect both ways and add three rates each to the initial $14$. No edge loops. Since only $B$ feeds $O$, both observed entries of $R=\sum_{i\ge0}A^is^{-i-1}$ start at $s^{-3}$. Multiplying by monic $D$ gives the bounds.
\end{proof}

\begin{lemma}[Divisibility]\label{lem:kernel}
For every allowed graph the parent determinant in these coordinates is divisible by $t$ in the polynomial ring over $\mathbb Q$.
\end{lemma}
\begin{proof}
Work at $t=0$ over the surviving rate field. For $Xe_U=Xe_V=0$ and $e_O^TX=0$, conjugation by $I+\epsilon X$ modulo $\epsilon^2$ fixes $D$ and both observed resolvent entries. Thus $C=XA-AX$ preserves the coefficients to first order.

This commutator is injective in $X$. Indeed, retain only one edge per vertex $z\ne O$ decreasing distance to $O$, with distinct positive rates $\lambda_z$, and put $\lambda_O=0$. The matrix is triangular by distance. For eigenvalue $-\lambda_z$ set $h_z=1$, continue along the path by $h_y=\lambda_u h_u/(\lambda_y-\lambda_z)$ on $u\to y$, and set other entries to zero. This solves the eigenvector equations with $h_O\ne0$, including $h=e_O$ for zero. Hence $e_O^TA^i$, $0\le i<n$, span by Vandermonde on this basis and therefore generically. They annihilate any commuting $X$ as above.

Parent variations allow only parent off-diagonals (including row $T$, column $U$) and zero column sums except at $T$, whose negative sum recovers the leak variation. These $n^2-(3n-4)=d+2$ constraints on $d=(n-1)(n-2)$ entries include two identities $C_{OU}=C_{OV}=0$. Impose the rest except the sum at $O$. For $\sigma^T=\mathbf1^TX$, $\mathbf1^TC=\sigma^TA+m e_T^TX$ and $\sigma_U=\sigma_V=0$.
For each added $w$, $Ce_w=-(\rho I+A)Xe_w$ is supported on $w,v$. Outside these rows column $w$ of $\rho I+A$ vanishes and $X_{Ow}=0$. The minor omitting rows $w,v$ and columns $w,O$ is a signed cofactor of $\rho I+H$, with $H$ obtained by deleting $w$ from $A$ and independent of $\rho$. It is nonzero since the route via $B$ gives
\[
 [(\rho I+H)^{-1}]_{Ov}=bA_{Bv}\rho^{-3}+O(\rho^{-4}).
\]
Thus only $X_{ww}$ remains in that column, and its sum constraint gives $-\rho X_{ww}=0$.

Now $0=C_{iV}=f_1 X_{iB}$ for $i=S,T$. Sums at $V,U,B$ give successively $f_1\sigma_B=0$, $a\sigma_B+l\sigma_S=0$, $b\sigma_O=0$. Only $S$ feeds $T$, so $0=C_{TB}=bX_{TO}$. Since $\sigma$ vanishes at $O$ and all its destinations, the omitted sum follows. At most $d-1$ constraints remain. A nonzero solution gives a nonzero parent kernel variation, proving divisibility.
\end{proof}

\section{A Minor That Survives Deletion}
\begin{proposition}[Base certificates]\label{prop:base}
At $n=6$ assign the surviving rates $1,\ldots,\val{survivors}$ in the displayed order and write $J(t)$ for the parent Jacobian there. Delete the first row (the constant term of $D$) and the last column of $J(0)$ to obtain $M$. Then
\[
\begin{aligned}
 \det J(1)&=\val{full},\\
 \det J(0)&=0,\\
 [t]\det J(t)&=\val{slope},\\
 \det M&=\val{minor}.
\end{aligned}
\]
\end{proposition}
\begin{proof}
Expand $sI-A$ by permutations, omitting row $j$ and column $O$ with sign $(-1)^{j+O}$ for $N_j$. Collect coefficients as in Lemma~\ref{lem:slots}. Since each rate affects one column, unit differences give exact Jacobian columns. Evaluate at both endpoints by integer elimination. For the slope, sum determinants replacing one column of $J(0)$ at a time by the corresponding column of $J(1)-J(0)$. This is exact by multilinearity since each column is affine in $t$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:family}]
Lemmas~\ref{lem:slots} and~\ref{lem:kernel} and Proposition~\ref{prop:base} settle the base case. Assume a simple factor and full deleted rank.
\emph{Two paths.}
At $t=0$, $\det R_{\{p,q\},\{U,V\}}\ne0$ over the function field. Indeed, route inputs to sources by disjoint paths. For noninput sources use prefixes of $VBO$ and $UST$, possible by the excluded pairs. Give any input source its trivial path. The remaining input reaches $B,O$ via $B$, or $S,T$ along $UST$ or $VBOST$. Retain only path edges at positive rates. Up to order the submatrix is diagonal with leading series coefficients the path products. This covers all $\val{pairs}$ pairs. Separately $R_{Ov}\ne0$ via $B$.

\emph{Three columns.}
Differentiate before setting $\alpha=\beta=0$. The enlarged matrix then has diagonal blocks $A,-\rho$, upper right $\rho e_v$ and lower left zero. Thus the coefficient triple and old variations gain a factor $s+\rho$. For the space $W_n$ of all triples with the variation bounds of Lemma~\ref{lem:slots}, evaluation at $-\rho$ identifies $W_{n+1}/(s+\rho)W_n$ with triples of scalars by polynomial division, regardless of old rank.

At $-\rho$ the old $D$ is nonzero by independence of $\rho$. Subtract $R_{Oj}$ times the denominator row from numerator row $j$. The $\rho$ column becomes $(D,0,0)^T$. For $\alpha$, the perturbation is $(e_w-e_p)e_p^T$. By block inversion and $\delta R=R(\delta A)R$, the enlarged transfer derivative is
\[
 e_O^TR(s)\left(\frac{\rho e_v}{s+\rho}-e_p\right)R_{pj}(s).
\]
Multiply by $(s+\rho)D$ to obtain the adjusted numerator variation before evaluation. The pole cancels. Using $q$ similarly, the quotient matrix in order $\rho,\alpha,\beta$ at $-\rho$ is, with $c_*=\rho D R_{Ov}$,
\[
 Q=\begin{pmatrix}
 D & * & *\\
 0 & c_*R_{pU} & c_*R_{qU}\\
 0 & c_*R_{pV} & c_*R_{qV}
 \end{pmatrix}.
\]
Its determinant $Dc_*^2\det R_{\{p,q\},\{U,V\}}$ is a unit at $t=0$ by the paths and independence of $\rho$. This adds three independent columns after deletion. For the parent, append constant triples to the old monomial basis multiplied by $s+\rho$. This basis change is independent of $t$ and gives a block triangular Jacobian with diagonal blocks $J_n,Q$ after row subtraction. Thus the specialized determinant has order one. Specialization cannot lower polynomial order and Lemma~\ref{lem:kernel} excludes order zero, completing induction.

Full parent rank excludes constant rows. Removing any deleted constant rows preserves rank and fibers. For each map a nonzero maximal minor has closed null zero set by Fubini and induction off the common zero set of its coefficients in the last variable. The inverse function theorem on its selected components gives local injectivity on the dense open complement, also within the positive orthant.
\end{proof}

\subsection{From local recovery to finite fibers}
Definition~2.10 of~\cite{chan2021} also asks whether fibers are infinite. We can rule this out for a generic rate vector. The selected $3n-5$ components $Y$ of $G$ have image containing an open set, hence are algebraically independent. By equality of transcendence degrees each $x_i$ is algebraic over $\mathbb R(Y)$. Clear denominators. Outside the null set of vanishing leading coefficients, fixing $Y$ leaves finitely many choices per coordinate, also for positive rates.
\section{A Degree Obstruction}
We compute the ramification index and residue degree directly (compare the \href{https://stacks.math.columbia.edu/tag/0EXQ}{Stacks Project inequality} and \href{https://stacks.math.columbia.edu/tag/0C1F}{tame differential formula}).

\begin{theorem}[Degree under restriction]\label{thm:degree}
Let $q,r\ge0$ be integers and $F$ a square complex polynomial map in $q+1$ variables $(x,t)$. Write $G(x)=F(x,0)$. Suppose $\det J_F\ne0$ and $t^r\mid\det J_F$. If $J_G$ has generic rank $q$, both extensions below are finite and
\[
 [\mathbb C(x,t):\mathbb C(F)]
 \ge (r+1)[\mathbb C(x):\mathbb C(G)].
\]
In particular if $t\mid\det J_F$ and $F$ has a rational inverse then the deleted rank is strictly less than $q$.

For any real polynomial map in $q$ variables with generic rank below $q$, regardless of target dimension, outside a closed null set each point has infinite real fiber and local injectivity fails there. The good set is open, dense and of full measure, also relatively in the positive orthant.
\end{theorem}
\begin{proof}
Order $F=(Y,Z)$ with $\det Y_x(x,0)\ne0$ generically. Subscript zero denotes restriction. Both $F$ and $Y_0$ have algebraically independent components by the inverse function theorem. Equal transcendence degrees and finite generation give finiteness.

Let $P(y,z)$ be the monic minimal polynomial of $Z_0$ over $\mathbb C(Y_0)$, identifying $Y_0$ with $y$. By separability $P_z(Y,Z)$ is a unit at $t=0$ over $\mathbb C(x)$. Thus $L=P(Y,Z)$ has positive order $d$, finite by independence. In $\det J_{(Y,L)}=P_z(Y,Z)\det J_F$ the $x$ derivatives of $L$ have order at least $d$, while $L_t$ has order $d-1$ and unit cofactor. Thus $d-1=\operatorname{ord}_t\det J_F\ge r$.
Factor powers of $P$ from numerator and denominator in $\mathbb C(y)[z]$. By minimality each nonzero element of $\mathbb C(F)$ is thus a power of $L$ times a unit with residue in $\mathbb C(G)$. For a basis $h_1,\ldots,h_b$ of $\mathbb C(x)$ over $\mathbb C(G)$, a nontrivial $\mathbb C(F)$-combination has minimum coefficient order. Divide by the corresponding power of $L$ and reduce to see this by independence. Thus $t^jh_i$, $0\le j<d$, are independent since different groups have distinct orders modulo $d$. This gives the bound, excluding degree one when $r=1$.

For real rank $k<q$ take a nonzero maximal minor (empty for $k=0$). Off its closed null zero set, constant rank gives local fibers of dimension $q-k>0$, also within the open orthant.
\end{proof}

\subsection{Scope and Open Questions}
At generic points of $t=0$ the parent kernel is a line. Independence of the surviving columns forces each nonzero kernel vector to have nonzero $t$ component. To apply Theorem~\ref{thm:degree}, observe that complexification preserves nonzero minors and the simple factor. Setting the rate to zero removes precisely $UT$, and dropping constant coefficients leaves the generated field unchanged. Taking $q=3n-5$, $r=1$ gives parent degree at least twice the deleted degree, excluding a rational inverse. We leave global identifiability on positive rates, the single-input case and sizes $n\le5$ undecided.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Dividing\penalty5000{}Edge\penalty5000{}Counterexample} ($230$ public declarations axiom-checked in the sealed snapshot; $218$ declarations listed in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $2$ of $2$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $4$ of $4$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $5$ of $5$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 5/5 exact (automated check only). Witness module (Sanity.lean via DividingEdgeCounterexample/receipt.json): 3 of 3 binder-inhabitation checks checked by the kernel build.
\item \textbf{Companion Verification Dossier:} Verbatim Lean~4 definitions and theorem signatures ($48$ definitions, $5$ theorem signatures), $3$ of $3$ binder-inhabitation checks checked by the kernel build, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/arxiv-2102-04417-identifiability-of-linear-compa-prove}
\item \textbf{Palomar record:} \texttt{PALOMAR-\allowbreak{}2026-\allowbreak{}12-\allowbreak{}25-\allowbreak{}000133}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{1}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:family}: Deletion with full surviving rank & Lean Kernel & \texttt{Dividing\allowbreak{}Edge\allowbreak{}Counterexample.\allowbreak{}counterexample\_\allowbreak{}family\_\allowbreak{}all\_\allowbreak{}n\_\allowbreak{}ge\_\allowbreak{}6} \\
Lemma~\ref{lem:slots}: Coordinates & Lean Kernel & \texttt{Dividing\allowbreak{}Edge\allowbreak{}Counterexample.\allowbreak{}strong\_\allowbreak{}connectivity\_\allowbreak{}and\_\allowbreak{}polynomial\_\allowbreak{}degrees} \\
Lemma~\ref{lem:kernel}: Divisibility & Lean Kernel & \texttt{Dividing\allowbreak{}Edge\allowbreak{}Counterexample.\allowbreak{}t\_\allowbreak{}divides\_\allowbreak{}parent\_\allowbreak{}jacobian\_\allowbreak{}det} \\
Proposition~\ref{prop:base}: Base certificates & Lean Kernel & \texttt{Dividing\allowbreak{}Edge\allowbreak{}Counterexample.\allowbreak{}base\_\allowbreak{}n6\_\allowbreak{}exact\_\allowbreak{}certificates} \\
Theorem~\ref{thm:degree}: Degree under restriction & Lean Kernel & \texttt{Dividing\allowbreak{}Edge\allowbreak{}Counterexample.\allowbreak{}dividing\_\allowbreak{}edge\_\allowbreak{}field\_\allowbreak{}degree\_\allowbreak{}bound} \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\section*{Data Availability and Use of AI}
The companion supplies integer calculations and Lean~4 proofs of five of five compared statements without external hypotheses. Two lemmas and a proposition support the family theorem. The degree theorem is general. The finite-fiber argument and the application of the degree bound to this family are written deductions outside this count. Independent Palomar comparison is separate.

AI systems generated and checked the construction, proof, computation, formalization and manuscript. No human mathematician has yet refereed the proof.

\end{document}